\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
  urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}

\newcommand{\BB}{\mathcal B}
\allowdisplaybreaks[1]
\title[Cyclic binomial congruences]{Two cyclic binomial congruences and Sun's two-thirds truncation}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 26, 2026}
\hypersetup{pdftitle={Two cyclic binomial congruences and Sun's two-thirds truncation},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}

\begin{document}
\begin{abstract}
We prove the two-thirds truncation conjectured by Z.-W. Sun for a weighted sum of cubes of central binomial coefficients. The modulus is $p^{a+4}$ at odd primes and $2^{a+6}$ at the even prime. The proof uses two cyclic congruences for normalized binomial moments on triangles of integer indices. One triangle controls the unit terms. The other gives the correction when a central binomial coefficient is divisible by the prime. A polynomial antiderivative and a count of the carries above a given digit reduce every height to these two calculations.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
For $j\ge0$ and $N\ge1$ put
\[
 B_j=\binom{2j}j,\qquad F(N)=\sum_{k=0}^{N-1}(21k+8)B_k^3.
\]
Z.-W. Sun proposed the two-thirds cutoff in \cite[Conjecture~1.3, (1.18)]{sun11} and again in \cite[Conjecture~21(iii)]{sun19}. His full cutoff and half cutoff involve different endpoint terms. For those two cutoffs see also Zhang, Zhang and Wu \cite[Theorem~1]{zzw} and the multiplier formulas of Pineda Montoya \cite[Theorem~F(2)--(3)]{blocks}, the latter addressing parts (i) and (ii) of the 2019 question. Here we treat the third part independently of those multiplier formulas. In particular, only the first assertion of the earlier Conjecture~1.3 is at issue.

\begin{introtheorem}[Two-thirds truncation]\label{main}
Let $p$ be a prime and $a\ge1$ an integer such that $p^a\equiv1\bmod3$. Then
\[
 F\left(\frac{2p^a+1}{3}\right)\equiv8p^a\pmod{p^{a+5+(-1)^p}}.
\]
\end{introtheorem}
The last summand has index $\lfloor2p^a/3\rfloor$. We prove the theorem in \S\ref{finish}.

For $s,t\ge0$ write $H_s^{(r)}=\sum_{j=1}^s j^{-r}$, $H_s=H_s^{(1)}$ and
\begin{align*}
 w_s(k)&=\binom{2s}{s+k}/B_s,\qquad
 D(s,t)=H_s^{(2)}+H_t^{(2)}+
    2\sum_{k=1}^{\min(s,t)}\frac{w_s(k)w_t(k)}{k^2},\\
 C(s,t,u)&=D(s,t)+D(t,u)+D(u,s).
\end{align*}
A binomial coefficient outside the natural range is zero.
The following result makes no restriction on the prime modulo three.

\begin{introtheorem}[Two triangles]\label{tri}
Let $p>3$ be prime and $h=(p-1)/2$. For integer triples we have
\begin{align*}
 C(s,t,u)&\equiv0\pmod{p^2}
 &&(s+t+u=p-1,\quad 0\le s,t,u\le h),\\
 p^2C(s,t,u)&\equiv-2\pmod p
 &&(s+t+u=2p-1,\quad h<s,t,u<p).
\end{align*}
\end{introtheorem}
We prove Theorem~\ref{tri} in \S\ref{cycles}. In the second triangle the factor $p^2$ clears the possible denominators. The upper value is needed even though the main term is governed by the first triangle.

\begin{introcorollary}[Central and adjacent indices]\label{centres}
Put $l=\lfloor p/3\rfloor$ for $p>3$. If $p=3l+1$ then $D(l,l)\equiv0\bmod p^2$. If $p=3l+2$, set $c=2l+1$ and
\[
 T_l=\sum_{i=0}^{l}\frac{\binom li^2}{(i-c)^2}.
\]
Then
\[
 cB_l^2 T_l\equiv1\pmod p,\qquad D(l,l)+B_cT_l\equiv0\pmod{p^2}.
\]
\end{introcorollary}
See \S\ref{cycles}. The correction $B_c T_l$ has valuation exactly one. Discarding the terms with an extra carry would therefore lose the last digit.

\section{Proof strategy and dependencies}
We evaluate the cyclic moments by moving one unit from one coordinate to another. Their constant values come from boundary triples. A second calculation converts Andersen's finite expression for $F$ to a product and a sum of rational squares. An index with sufficiently few trailing zero digits contributes no correction. Only one or two upper digits survive, with the second triangle contributing precisely in the two-digit case.
\begin{center}
\begin{tikzpicture}[box/.style={draw,align=center,text width=35mm,inner sep=4pt,font=\small,minimum height=10mm},
result/.style={box,fill=gray!12,thick},arr/.style={-{Stealth[length=2mm]}}]
\node[box](f) at (0,0) {Vandermonde\\and reflection};
\node[box](g) at (4.7,0) {Harmonic sums\\and boundary values};
\node[box,dashed,draw=citeblue](a) at (9.4,0) {Andersen identity\\\cite[(1.17)]{sun11}};
\node[result](b) at (2.35,-1.55) {Theorem~\ref{tri}\\cyclic congruences};
\node[box](j) at (9.4,-1.55) {Antiderivative\\Lemma~\ref{hermite}};
\node[result](c) at (2.35,-3.15) {Corollary~\ref{centres}\\central values};
\node[box](k) at (9.4,-3.15) {Upper digits\\\S\ref{valuation}};
\node[box](d) at (5.875,-4.75) {One or two digits\\\S\ref{finish}};
\node[result](e) at (5.875,-6.3) {Theorem~\ref{main}};
\draw[arr](f)--(b);\draw[arr](g)--(b);\draw[arr](a)--(j);
\draw[arr](b)--(c);\draw[arr](j)--(k);
\draw[arr](c)--(d);\draw[arr](k)--(d);\draw[arr](d)--(e);
\end{tikzpicture}
\end{center}
Shaded boxes denote the principal statements. We include a telescoping proof of the earlier identity in the dashed box.

\section{Moving between adjacent triples}\label{cycles}
Throughout this section let $p>3$ and $h=(p-1)/2$.
\begin{lemma}\label{increment}
For positive $s$ and nonnegative $t$ one has
\[
 D(s,t)-D(s-1,t)=\frac{B_{s+t}}{s^2 B_s B_t}.
\]
For $0\le j<h$,
\begin{equation}\label{reflection}
 B_j B_{p-1-j}\equiv-\frac{p}{2j+1}\pmod{p^2}.
\end{equation}
\end{lemma}
\begin{proof}
For $0\le k\le s$, $w_{s-1}(k)=(1-k^2/s^2)w_s(k)$. Thus after multiplication by $s^2$ the difference equals $\sum_{k\in\mathbb Z}w_s(k)w_t(k)$, with $w_s(-k)=w_s(k)$. Vandermonde's convolution gives the result by extracting the coefficient of degree $s+t$ in $(1+x)^{2s}(1+x)^{2t}$. For \eqref{reflection}, factorial cancellation gives
$B_{p-1}/p=\prod_{i=1}^{p-2}(1+p/i)/(p-1)\equiv-1\bmod p$.
The ratio of the products at $j+1$ and $j$ reduces to $(2j+1)/(2j+3)$ for $0\le j<h-1$, using $B_{n+1}/B_n=2(2n+1)/(n+1)$.
\end{proof}

\begin{lemma}\label{move}
On the lower triangle $C$ is constant modulo $p^2$. On the upper triangle $p^2C$ is constant modulo $p$.
\end{lemma}
\begin{proof}
Write $N=p-1$ or $2p-1$, respectively. In each triangle consider a step from $(s-1,t,u+1)$ to $(s,t,u)$ with both endpoints admissible. In particular $2u+1,2s-1,s,u+1$ are units. For an index $j$ in the triangle other than $h$ one has
\[
 B_{N-j}B_j\equiv\frac{\lambda p}{2j+1}\pmod{p^2},
 \qquad
 \lambda=\begin{cases}-1&N=p-1,\\2&N=2p-1.\end{cases}
\]
The lower case is \eqref{reflection}. For the upper case take $v=p-1-j<h$. The binomial theorem gives $B_{p+v}\equiv2B_v\bmod p$ by extracting the coefficient of $x^{p+v}$ in $(1+x^p)^2(1+x)^{2v}$ modulo $p$. Since $p\mid B_j$, \eqref{reflection} at $v$ gives the claim.

Put $M=\lambda p/(B_s B_t B_u)$. We allow $t=h$ on the lower triangle. By Lemma~\ref{increment} the changes in $D(s,t)$ and $D(t,u)$ sum, after division by $M$, to
\begin{equation}\label{pair}
 \frac{1}{s^2(2u+1)}-
 \frac{1}{(u+1)^2(2s-1)}
 \frac{B_s B_u}{B_{s-1}B_{u+1}}
 =\frac{u+1-s}{s^2(2u+1)(u+1)}
 \pmod p .
\end{equation}
The computation is in $\mathbb F_p$. In fact $v_p(M)=1$ below and $-2$ above. The respective products involving the complementary indices $u,s-1$ are both covered by the reflection formula.

The exact change in the third term is
\begin{align*}
 D(s,u)-D(s-1,u+1)
 &=\frac{B_{s+u}}{B_s B_u}
 \left(\frac1{s^2}-\frac{2s-1}{s(2u+1)(u+1)}\right)\\
 &=\frac{B_{N-t}}{B_s B_u}
 \frac{(u+1-s)(2u+2s+1)}{s^2(2u+1)(u+1)}.
\end{align*}
When $t\ne h$, division by $M$ and $2u+2s+1\equiv-(2t+1)\bmod p$ give the negative of \eqref{pair}. When $t=h$ we are in the lower triangle, $2u+2s+1=p$ and $B_{N-t}B_t=B_h^2\equiv1\bmod p$. Consequently $B_{N-t} B_t(2u+2s+1)/(\lambda p)$ still reduces to $-1$. Thus every step changes $C$ by an element of $pM\mathbb Z_p$. Any two admissible triples are connected by steps of this type and their permutations, moving a unit from a coordinate in excess to a coordinate in deficit until the target is reached.
\end{proof}

\begin{lemma}\label{harmonic}
Put $L=H_h^{(3)}$ and $O_k=\sum_{i=1}^k(2i-1)^{-1}$. Then
\[
 H_h^{(2)}\equiv-\frac{7p}{6}L\pmod{p^2},
 \qquad
 \sum_{k=1}^h\frac{O_k}{k^2}\equiv-\frac78 L\pmod p.
\]
\end{lemma}
\begin{proof}
Write $J=H_{p-1}^{(2)}$ and $H=H_h^{(2)}$. Pairing $j$ and $p-j$ gives
$J\equiv2H+2pL\bmod p^2$. Splitting the even integers $2,4,\ldots,2p-2$ at $p$ gives
\[
 J/4\equiv J-2p\sum_{\substack{1\le j<p\\j\ {\rm odd}}}j^{-3}
 \equiv J+pL/4\pmod{p^2},
\]
since $\sum_{j=1}^{p-1}j^{-3}\equiv0\bmod p$. Thus $J\equiv-pL/3$ and the first assertion follows.

Let $A=\sum_{1\le i<j\le h}i^{-1}j^{-2}$ and $E=\sum_{1\le i<j\le h}i^{-2}j^{-1}$. Then $A+E=H_hH-L\equiv-L\bmod p$. Reversing the indices in the upper half and using $H\equiv0\bmod p$ for the mixed terms gives
\[
 A-E\equiv\sum_{1\le i<j<p}i^{-1}j^{-2}\equiv\BB_{p-3}\pmod p,
 \qquad L\equiv-2\BB_{p-3}\pmod p,
\]
where $\BB_n=\BB_n(0)$ denotes the Bernoulli number. We detail the last evaluations. Define $\BB_n(x)$ by the coefficients of $z^n/n!$ in $ze^{xz}/(e^z-1)$. Taking finite differences and separating the two residue classes modulo two gives
\[
 \sum_{i=0}^{j-1}i^d=\frac{\BB_{d+1}(j)-\BB_{d+1}}{d+1}\quad(d>0),
 \qquad\BB_n(1/2)=(2^{1-n}-1)\BB_n .
\]
The coefficients through degree $p-2$ are $p$-integral by series division. For the double sum multiply the power sum for $d=p-2$ by $j^{p-3}$ and sum over $1\le j<p$. The constant Bernoulli term of index $p-1$ cancels before reduction. Only the power $j^{p-1}$ contributes, with total $-\binom{p-1}{p-3}\BB_{p-3}/(p-1)\equiv\BB_{p-3}\bmod p$. For $L$ take $d=p-4$ and $j=h+1\equiv1/2\bmod p$.

It follows that $A\equiv-3L/4$ and $E\equiv-L/4\bmod p$. Since $O_k\equiv-(H_h-H_{h-k})/2\bmod p$ we obtain
\[
 \sum_{k=1}^h \frac{O_k}{k^2}\equiv
 \frac12\sum_{n=2}^h\sum_{k=1}^{n-1}\frac{1}{k^2(n-k)}
 =\frac{E+2A}{2}\pmod p.
\]
The equality uses $1/(k^2(n-k))=1/(nk^2)+(1/k+1/(n-k))/n^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tri}]
On the lower triangle use $(h,h,0)$. The formula
\[
 w_h(k)=(-1)^k\prod_{i=1}^k\frac{1-p/(2i-1)}{1+p/(2i-1)}
 \equiv(-1)^k(1-2pO_k)\pmod{p^2}
\]
gives $C(h,h,0)\equiv6H_h^{(2)}-8p\sum_{k=1}^hO_k/k^2\equiv0\bmod p^2$ by Lemma~\ref{harmonic}.

On the upper triangle take $(h+1,h+1,p-2)$. By the ratio for $B_j$ and \eqref{reflection},
\[
 B_{h+1}/p\equiv4(-1)^h,\qquad B_{p-2}/p\equiv-1/6\pmod p.
\]
In $p^2D(h+1,t)$ for $t=h+1,p-2$ only $k=h,h+1$ contribute modulo $p$. Indeed, $\binom{p+1}{h+1-k}$ reduces to 1 there and to zero for the other positive $k\le h+1$. Both values of $1/k^2$ reduce to 4. Thus
\[
 p^2D(h+1,h+1)\equiv\frac{2\cdot 2\cdot4}{16}=1\pmod p .
\]
For the other pair the two binomial coefficients in the numerator sum to
\[
 \sum_{k=h}^{h+1}\binom{2p-4}{p-2-k}
 =\binom{2p-3}{h-1}
 \equiv(-1)^{h-1}\binom{h+1}2\equiv(-1)^h/8\pmod p.
\]
Hence $p^2D(h+1,p-2)\equiv-3/2\bmod p$. This gives the upper value $1-3=-2$. Lemma~\ref{move} extends both evaluations to the respective triangles.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{centres}]
For $p=3l+1$ use $(l,l,l)$ in the lower triangle. For $p=3l+2$ use $(l,l,l+1)$ there. Lemma~\ref{increment} gives
\[
 0\equiv 3D(l,l)+2\frac{B_c}{(l+1)^2B_lB_{l+1}}
 =3D(l,l)+\frac{B_c}{(l+1)cB_l^2}\pmod{p^2}.
\]
As $3(l+1)=p+1$ and $p\mid B_c$, this gives $D(l,l)\equiv-B_c/(cB_l^2)\bmod p^2$.

Now $(c,c,c)$ lies in the upper triangle. Since $2c=p+l$, for $0\le i<c$ the coefficient $\binom{2c}i$ reduces to $\binom li$ modulo $p$. Taking $i=c-k$ and using $B_c/p\equiv-1/(cB_l)\bmod p$ from \eqref{reflection}, we get
\[
 -2\equiv3p^2D(c,c)\equiv6c^2B_l^2T_l\pmod p.
\]
Since $3c=2p-1$ this proves $cB_l^2T_l\equiv1\bmod p$ and completes the proof.
\end{proof}

\section{An exact finite identity}
We recall Andersen's identity as recorded in \cite[(1.17)]{sun11},
\begin{equation}\label{andersen}
 F(n)=4n B_n A(n),\qquad A(n)=\sum_{k=0}^{n-1}\binom{n+k-1}k^2 .
\end{equation}
Indeed set $a_n(k)=\binom{n+k-1}k^2$ and $R(k)=k^2(2k+3n)/n^2$. The ratio of adjacent terms gives
\[
 2(2n+1)a_{n+1}(k)-na_n(k)
 =R(k+1)a_n(k+1)-R(k)a_n(k).
\]
Summation over $0\le k<n$ and addition of $2(2n+1)a_{n+1}(n)$ gives
$2(2n+1)A(n+1)-nA(n)=(21n+8)B_n^2/4$.
Multiplication by $4B_n$ proves the recurrence for \eqref{andersen}, whose initial value at $n=1$ is 8.

\begin{lemma}\label{hermite}
For integers $m\ge1$ and $q=3m+1$ we have
\begin{equation}\label{product}
 \frac{F(2m+1)}{8q}=
 \prod_{i=1}^m\left(1-\frac{q^2}{i^2}\right)^2
 \left(1-2q^2\sum_{k=1}^m\frac{w_m(k)^2}{k^2-q^2}\right).
\end{equation}
\end{lemma}
\begin{proof}
Let $V$ be the polynomial of degree at most $4m+1$ with $V(0)=0$ and $V(y+1)-V(y)=\binom y{2m}^2$. It exists uniquely by taking differences in the binomial basis. The double zeros at $0,\ldots,2m-1$ give $V(j)=0$ and $V'(j)=b$ for a common $b$ at $0\le j\le2m$. With $P(x)=\prod_{j=-m}^m(x-j)$ partial fractions give
\[
 \frac{V(m+x)}{P(x)^2}=\sum_{j=-m}^m\frac b{P'(j)^2(x-j)}.
\]
The rational function is proper and has at most simple poles. The leading coefficient of $V$ is $1/((4m+1)(2m)!^2)$. By Vandermonde's convolution $\sum_jP'(j)^{-2}=B_{2m}/(2m)!^2$, so the coefficients of $x^{-1}$ at infinity give $b=1/((4m+1)B_{2m})$. In particular $4(2m+1)B_{2m+1}b=8$. Since $m+q=4m+1$, summing the differences gives $V(m+q)=A(2m+1)$. Use \eqref{andersen}, pair $j$ and $-j$ in the partial fractions at $x=q$, and use $P'(0)^2/P'(j)^2=w_m(j)^2$ to get \eqref{product}.
\end{proof}

\section{Which digits contribute?}\label{valuation}
Fix $q=p^a\equiv1\bmod3$, $m=(q-1)/3$. Thus $p\ne3$. For $p=3l+1$ the $a$ digits of $m$ are all $l$. For $p=3l+2$, including $p=2$, the height $a$ is even, and the digits are $c,l,c,l,\ldots,c,l$ from low to high with $c=2l+1$. This follows by grouping pairs and using $(p^2-1)/3=pl+c$. Leading zero digits are allowed.

\begin{lemma}\label{loss}
Let $1\le k\le m$ and $d=a-v_p(k)$. Then
\[
 v_p(w_m(k))\ge
 \begin{cases}
 0 & (p\equiv1\bmod3),\\
 -\lfloor d/2\rfloor & (p\equiv2\bmod3).
 \end{cases}
\]
\end{lemma}
\begin{proof}
Use $w_m(k)=m!^2/((m+k)!(m-k)!)$. In the factorial valuation formula the contribution of $p^j$ is
\[
 2\lfloor m/p^j\rfloor-\lfloor(m+k)/p^j\rfloor-\lfloor(m-k)/p^j\rfloor.
\]
It vanishes for $j\le a-d$ and $j>a$. A negative contribution is $-1$ and requires the fractional part of $m/p^j$ to be at least $1/2$, by the subadditivity bound on the two subtracted floors. This is a carry out of the first $j$ digits of $m+m$. In the first case there are no carries. In the second case a digit $c$ produces a carry, and $2l+1<p$ precludes a carry out of a digit $l$. Thus only odd $j$ are possible. There are $\lfloor d/2\rfloor$ of these in $a-d<j\le a$ since $a$ is even.
\end{proof}

In particular,
\begin{equation}\label{rate}
 v_p\left(\frac{q^2 w_m(k)^2}{k^2-q^2}\right)
 \ \ge\ 2d-2\lfloor d/2\rfloor .
\end{equation}
This is at least two for all $d\ge1$ and at least four for $d\ge3$. For $p\equiv1\bmod3$ we have the stronger bound $2d$.

\begin{lemma}\label{delete}
Suppose $p\ge5$. For $M\ge t\ge1$, $0\le r<p$,
\[
 \frac{w_{pM+r}(pt)}{w_M(t)}\equiv1\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
For every $v\ge0$ remove the multiples of $p$ in $(pv+r)!$ to obtain
\begin{equation}\label{factorial}
 \frac{(pv+r)!}{p^v v!}\equiv (p-1)!^v r!(1+pvH_r)\pmod{p^2}.
\end{equation}
Indeed each full block of units divided by $(p-1)!$ reduces to $1$ modulo $p^2$ because $H_{p-1}\equiv0\bmod p$. The remaining block after division by $r!$ contributes the displayed linear term. Apply \eqref{factorial} to $v=M,M+t,M-t$. All factors cancel modulo $p^2$, since $2M=(M+t)+(M-t)$.
\end{proof}

\section{The leading two digits of the index}\label{finish}
For $p=3l+2\ge5$ set $M=pl+c$, where $c=2l+1$. We first evaluate the extra terms coming from $d=2$. Define
\[
 R=\sum_{\substack{1\le t\le M\\ p\nmid t}}\frac{\binom{2M}{M+t}^2}{t^2}.
\]

\begin{lemma}\label{rectangle}
One has $v_p(B_M)=1$, $(B_M/p)^2\equiv1\bmod p$ and
\[
 R\equiv\tfrac12B_c T_l\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
As $2M=pc+l$, \eqref{factorial} gives $B_M/p\equiv-1/(c!l!)\bmod p$, whose square is one since $c+l=p-1$ and $(p-1)!\equiv-1\bmod p$. Write $M+t=pj+i$ with $0\le i<p$. Modulo $p$, the coefficient of $x^{pj+i}$ in $(1+x)^{2M}$ is $\binom cj\binom li$, by expanding $(1+x^p)^c(1+x)^l$. Squaring excludes all terms modulo $p^2$ except the rectangle
\[
 l+1\le j\le c,\qquad 0\le i\le l.
\]
Indeed $M+t>M$ excludes $j=l$ when $i\le l$, and $i<c$ ensures $p\nmid t$ there.

Put $U_i=\binom li^2/(i-c)^2$. Using \eqref{factorial} and $t=i-c+p(j-l)$, each summand reduces modulo $p^2$ to
\[
 \binom cj^2 U_i
 \left(1+2p\left(cH_l-jH_i-(c-j)H_{l-i}-\frac{j-l}{i-c}\right)\right).
\]
Under $i\mapsto l-i$ the denominator $i-c$ changes sign modulo $p$ since $l-2c=-p$. Thus $U_i$ is preserved modulo $p$ and $\sum_i U_i/(i-c)\equiv0\bmod p$. Moreover $\sum_iU_i H_i\equiv\sum_i U_i H_{l-i}\bmod p$. The sum over $i$ of $U_i$ times the inner parentheses is therefore independent of $j$ modulo $p$. Since $c$ is odd,
\[
 \sum_{j=l+1}^c\binom cj^2=\tfrac12 B_c\equiv0\bmod p
\]
by Vandermonde's convolution and $p<2c<2p$. This kills the whole linear correction and leaves $\tfrac12B_c T_l$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
When $p=2$ each factor $(1-q^2/i^2)^2$ in \eqref{product} is $1\bmod8$ since $v_2(i)<a$. The other factor is $1\bmod8$ by \eqref{rate} and the factor 2 in front of the sum. Multiplication by $8q$ gives the required exponent $a+6$.

For $p\ge5$, only indices $i=p^{a-1}t$ with $1\le t\le l$ affect the product modulo $p^4$. Its value is $1-2p^2H_l^{(2)}\bmod p^4$. In the other factor we may replace $k^2-q^2$ by $k^2$ since the relative error has valuation $2d$ and \eqref{rate} is at least two. For $d=1$, repeated use of Lemma~\ref{delete} gives $w_m(p^{a-1}t)/w_l(t)\equiv1\bmod p^2$. The corresponding correction is
\[
 -2p^2\sum_{t=1}^l w_l(t)^2/t^2\pmod{p^4}.
\]
Together these contributions give $1-p^2D(l,l)$ modulo $p^4$, since products of corrections vanish at this precision. For $p=3l+1$ all remaining summands vanish by Lemma~\ref{loss}. Corollary~\ref{centres} proves the assertion in this case.

If $p=3l+2$, the remaining indices have $d=2$, so $k=p^{a-2}t$ with $1\le t\le M$ and $p\nmid t$. The two highest digits of $m$ give $\lfloor m/p^{a-2}\rfloor=M$. By Lemma~\ref{delete} we may replace $w_m(k)$ by $w_M(t)$ with a relative error divisible by $p^2$, sufficient by \eqref{rate}. The extra term is therefore
\[
 -\frac{2p^4}{B_M^2}R
 \equiv -p^2B_c T_l\pmod{p^4}
\]
by Lemma~\ref{rectangle}, using $p\mid B_c$. Consequently
\[
 F(2m+1)/(8q)\equiv1-p^2\bigl(D(l,l)+B_cT_l\bigr)\equiv1\pmod{p^4}
\]
by Corollary~\ref{centres}. This completes the proof.
\end{proof}

At $p=5$ the lower moment is $D(1,1)=5/2$, which is nonzero modulo 25. The rectangle contributes $B_3T_1=20(1/9+1/4)=65/9$. Their sum is $175/18$, divisible by 25. This is the smallest odd prime for which the second triangle is needed.

\section{Code and reproducibility}

The code, exact-arithmetic output records and computational certificates
for this manuscript are deposited in the common reproducibility archive
\cite{zenodoR5}, DOI
\href{https://doi.org/10.5281/zenodo.25674100}{10.5281/zenodo.25674100}.
The archive's \path{PAPER_INDEX.csv} identifies the scripts and their
matching recorded outputs for this paper. The files are located in \path{Reproducibility/R3}.
The root \path{README.md} and the README in each calculation directory
give replay instructions, required software, the role of the finite
checks and the optional CUDA configuration. The archive distinguishes
calculations used in proofs from numerical diagnostics and retained
historical tests. The SHA-256 manifest identifies the exact deposited
files. Finite prime sweeps are not substitutes for arguments valid at
all primes.

Run \path{python3 check_triangles.py} with Python 3.10 or later and assertions enabled. It tests all admissible triples over the rationals at primes from 5 to 43, the rectangle and central values, Theorem~\ref{main} for $p^a\le2000$ and \eqref{product} for $1\le m\le40$. A separate check of central values with \path{heights85.py} and \path{heights85.cu} on a GeForce RTX 3050 covered 6,055 primes from 5 to 59,999, including 3,041 congruent to two modulo three. See \path{heights85.json}. The proof is independent of these tests.

\section{Provenance statement}
ChatGPT and Codex assisted with the mathematical derivations, literature review, drafting and exact calculations. This proposed proof awaits independent human review. It has not been formalized.

\end{document}